\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Baris Ari},
  pdftitle={Pointwise estimates for sums of four binary squares}]{hyperref}

\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\len}{\operatorname{len}}

\title{Pointwise estimates for sums of four binary squares}
\author{Baris Ari\\\small Independent Researcher \(\cdot\) BarisLabs}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We estimate the ordered and unordered counts of representations of
\(N\) as a sum of four binary squares. Both counts have order \(N\)
along some sequences and order \(N^{3/2}\) along others. We count
exactly the representations in which at least three summands share
the greatest block width. The remaining counts are of order \(N\)
as \(N\) grows.
A rational sum of interval lengths estimates this remainder in the
ordered case, and one twenty-fourth of that sum does so in the unordered
case. Both absolute errors are \(O(\sqrt N\log N)\). The resulting
estimates have vanishing relative error along the full sequence of
targets and can be evaluated in polynomial time in the bit length of
\(N\). The executable formulas, error bounds and limits have a Lean formalisation.
\end{abstract}

A positive binary square is the integer obtained by writing a binary
word beginning with \(1\) twice in succession. For instance,
\(45=(101101)_2\) repeats the word \(101\). For a word of width
\(m\ge1\), write \(D=2^m\). Its block coefficient \(x\) is an integer in
\([D/2,D)\), and the square is \((D+1)x\). For the square \(0\) we set
both width and coefficient to zero. A coefficient determines its square, since
the binary length of a positive coefficient determines its width.
Ordering the squares by value also orders them by width.

Let \(R(N)\) count ordered quadruples of binary squares with sum \(N\),
and let \(U(N)\) count the nondecreasing quadruples. Both allow zero
and repetitions. For example, the two nondecreasing quadruples at
\(N=30\) are \((0,0,15,15)\) and \((0,10,10,10)\), with six and four
orders respectively. Madhusudan, Nowotka, Rajasekaran and Shallit
ask for estimates for these counts after Conjecture~14 of their MFCS
paper~\cite[p.~18:13]{mfcs}. Their existence theorem ensures at least
one representation for every \(N>686\). Jeffrey Shallit contributed the two
sequence entries, A290335 and A298731~\cite{ordered,unordered}.

Call a quadruple \emph{exceptional} if at least three summands have
the greatest width. This includes the all-zero quadruple. Let \(E_R(N)\)
and \(E_U(N)\) count the exceptional quadruples in the two conventions.
Write \(R_0=R-E_R\) and \(U_0=U-E_U\) for the counts of the retained
quadruples. For \(N>0\) put
\(M=\lfloor\log_4(2N)\rfloor\), and for \(N=0\) put \(M=0\).
Write \(K=2^M\). Every positive summand of width \(m\) is at least
\(4^m/2\), so \(m\le M\).

\begin{theorem}\label{thm:main}
The rational-valued function \(F\) defined by the
finite sum~\eqref{eq:F} satisfies, for every \(N\ge0\),
\[
 \bigl|R(N)-(E_R(N)+F(N))\bigr|\le480MK,\qquad
 \bigl|U(N)-(E_U(N)+F(N)/24)\bigr|\le20MK .
\]
Section~\ref{sec:exceptions} gives \(E_R,E_U\) explicitly. Both
estimates divided by their respective counts tend to \(1\) as
\(N\to\infty\), as do \(F/R_0\) and \(F/(24U_0)\).
The formulas can be evaluated exactly in polynomial time in the
bit length of \(N\).
\end{theorem}

In an exceptional quadruple, the terms at the greatest width share
a divisor. This can give many representations at some targets.
For the remaining positive quadruples, fixing the widths, the
shortest coefficient and an integer carry leaves one free coefficient.
An interval length estimates its number of admissible values. Zero
and repeated values account for the adjustment to the error bounds.

\section{Three or four summands of greatest width}\label{sec:exceptions}

For \(N=0\) set \(E_R=E_U=1\). For \(1\le N<4\) set
\(E_R=E_U=0\). For \(N\ge4\), the only possible greatest width in an
exceptional tuple is \(m=\lfloor\log_4N\rfloor\). In fact, at scale
\(D=2^m\) two terms of width \(m\) already sum to at least \(D^2\),
and each term is at most \(D^2-1\). Thus \(D^2\le N<4D^2\).

Set \(A=D+1\). Let \(Y_m\) consist of the binary squares of width less
than \(m\) that are congruent to \(N\) modulo \(A\). Include zero
if \(A\mid N\). Every such square is less than \(D^2/4\le N\).
For \(1\le j<m\), set \(q=2^{m-j}\). The only possible
block coefficient \(x\) at width \(j\) satisfies
\[
 (q-1)x=qN\bmod A.
\]
Here the right-hand side is the least nonnegative residue. Indeed
\(q(2^j+1)=A+q-1\), the quantity \((q-1)x\) lies in \([0,D)\),
and \(q\) is coprime to the odd integer \(A\). Check that the quotient
is integral and in \([2^{j-1},2^j)\). This takes one test per shorter
width.

Write \(C_h(D,s)\) for the number of ordered \(h\)-tuples of
coefficients in \([D/2,D)\) with sum \(s\), and \(C_h^*(D,s)\) for the
nondecreasing count. A nonintegral \(s\) gives zero. The two possibilities
are four terms of width \(m\) or three such terms and one shorter term.
The shorter term can occupy any of four positions when order matters.
Consequently, at the width selected above,
\begin{align}
 E_R(N)&=C_4(D,N/A)+4\sum_{z\in Y_m} C_3(D,(N-z)/A),\notag\\
 E_U(N)&=C_4^*(D,N/A)+\sum_{z\in Y_m} C_3^*(D,(N-z)/A).
 \label{eq:exceptions}
\end{align}

For integral \(s\), set \(L=D/2\) and \(k=s-hL\).
The two counts are the coefficients of \(X^k\) in
\[
 (1+X+\cdots+X^{L-1})^h,\qquad
 G_{h,L}(X)=\prod_{i=1}^{h}\frac{1-X^{L+i-1}}{1-X^i},
\]
respectively, with coefficient zero for negative \(k\).
Subtracting \(L\) from each entry leaves entries in \([0,L)\) and
proves the ordered formula. For the nondecreasing formula, separate
the shifted tuples that start with zero
from tuples whose entries are all positive. Removing the first zero
or subtracting one from every entry gives the recurrence
\(G_{h,L}=G_{h-1,L}+X^hG_{h,L-1}\) for \(h\ge1\), \(L\ge2\).
The product satisfies this recurrence because the two terms on the
right divided by the product sum to
\[
 \frac{(1-X^h)+X^h(1-X^{L-1})}{1-X^{L+h-1}}=1.
\]
The empty tuple and the case \(L=1\) both give the polynomial \(1\).
This is the classical Gaussian polynomial for partitions in a
rectangle~\cite[\S26.9]{dlmf}.

To extract just one coefficient, write each product as
\(Q(X)/(1-X^p)^h\), with \(p=1\) for the ordered product and \(p=12\)
for the nondecreasing product. The ordered numerator is
\((1-X^L)^h\). In the nondecreasing case replace each
\((1-X^i)^{-1}\) by
\((1+X^i+\cdots+X^{12-i})/(1-X^{12})\), valid for \(1\le i\le h\le4\).
Each numerator \(Q\) is a product of a bounded number of short
polynomials, independently of \(D\). A term \(Q_eX^e\) contributes
\(Q_e\binom{r+h-1}{h-1}\) when \(k-e=pr\) for an integer \(r\ge0\),
and zero otherwise. This follows by expanding \((1-X^p)^{-h}\).

\section{The sum of interval lengths}\label{sec:lines}

Consider positive width patterns \(1\le l\le j\le i\le m\le M\)
with \(j<m\). Write \(D,I,J,B\) for \(2^m,2^i,2^j,2^l\).
For such a pattern the number of distinct placements of the four widths
in labelled positions is
\(\pi=24/\prod_v n_v!\), where \(n_v\) is the multiplicity of width \(v\).
Once the widths have been assigned, coefficients in positions of equal
width are still labelled. Choose a fixed order for the positions at
each width. Write \(x_1,x_2,x_3,w\) for the coefficients at scales
\(D,I,J,B\), respectively.

Fix the shortest coefficient \(w\in[B/2,B)\cap\Z\), and set
\[
 n=N-(B+1)w,\qquad
 a=D/J-1,\quad b=I/J-1,\quad g=\gcd(a,b).
\]
In particular \(a>0\) and \(0\le b\le a\). The residual equation
\[
 (D+1)x_1+(I+1)x_2+(J+1)x_3=n
\]
splits into two equations by introducing the integer carry
\(t=(D/J)x_1+(I/J)x_2+x_3\). With \(S=n-Jt\) and \(f=t-S\)
they read \(x_1+x_2+x_3=S\) and \(ax_1+bx_2=f\).
For \(x_2=u\) we obtain
\[
 x_1=(f-bu)/a,\qquad x_3=S-x_1-u.
\]
Let \(\mathcal I(w,t)\) be the interval of real \(u\) for which
\(x_1\in[D/2,D)\), \(u\in[I/2,I)\), and \(x_3\in[J/2,J)\).
Use length zero for an empty interval or a singleton. If either
eliminated coordinate is constant in \(u\), its test still has a
strict upper endpoint. Define
\begin{equation}\label{eq:F}
 F(N)=
 \sum_{\substack{1\le l\le j\le i\le m\le M,\ j<m\\
                  D^2\le2N,\ N<4D^2}}
 \pi\sum_{w\in[B/2,B)\cap\Z}
 \ \sum_{\substack{t\in\Z,\ 0\le Jt\le N\\g\mid f}}
 \frac{g}{a}\,\len\mathcal I(w,t).
\end{equation}
Every integral solution of the residual equation has a unique
carry, and conversely the two carry equations imply the residual
equation. A nonempty interval gives \(S>0\) and \(0<Jt=n-S<n\le N\).
Feasible real coefficients also give \(D^2/2\le N<4D^2\). The lower
bound uses the longest term alone. For the upper bound, \(J,B\le D/2\)
and \(D\ge4\), so the total is strictly less than
\(2D(D+1)+D(D/2+1)=(5/2)D^2+3D<4D^2\).
At most two values of \(m\) satisfy this scale condition.

\subsection*{Error for positive ordered quadruples}

For each \(w,t\), the congruence \(bu\equiv f\pmod a\) is equivalent
to integrality of \(x_1,x_3\) when \(u\) is integral. If \(g\nmid f\)
there is no solution. Otherwise the admissible \(u\) form one
arithmetic progression of step \(a/g\) intersected with
\(\mathcal I(w,t)\). For a bounded interval and a progression of step
\(s>0\), the count differs from its length divided by \(s\) by at most
one. This follows by rescaling to integer points on an interval and
rounding the endpoints, including the possible loss of an endpoint
when it is integral and excluded.

For fixed \(w\), as feasible real triples vary, \(x_1\) stays in an
interval of length at most \((I^2+J^2)/(D+1)\le2I\) by the
three-term sum equation. The sum of the ranges of \(u\) and \(x_3\)
is at most \(I/2+J/2\le I\). Thus \(S=n-Jt\) stays in an interval
of length at most \(3I\). There are at most \(1+3I/J\le4I/J\)
feasible integer carries, including those with singleton intervals.
With \(B/2\) choices of \(w\), the absolute error per pattern before
the weight \(\pi\) is at most \(2BI/J\).

Let \(R_+\) count the positive ordered quadruples in \(R_0\).
Summing the pattern errors over \(l\le j\) costs at most \(4I\), since
\(\sum_{l=1}^j 2^l\le2J\). The sum over \(j\le i\) gives at most
\(4mI\), the sum over \(i\le m\) at most \(8mD\).
Finally \(\sum_{m=1}^M m\,2^m\le2MK\) and \(\pi\le24\) give
\begin{equation}\label{eq:positive}
 |R_+(N)-F(N)|\le384MK .
\end{equation}

\section{Zero and repeated summands}\label{sec:order}

In a retained nondecreasing quadruple \(v_1\le v_2\le v_3\le v_4\),
put \(j=\operatorname{width}(v_2)<m=\operatorname{width}(v_4)\).
Write \(x_v\) for the coefficient of a square \(v\). The following
four cases cover every tuple containing zero or a repeated value.
In each row the recorded pair determines a known summand and the
displayed residual sum.
\[
\begin{array}{c|c|l}
 \text{Condition}&\text{Recorded pair}&\text{Residual sum}\\ \hline
 v_1=0   &(j,x_{v_3})&N-v_3=v_2+v_4\\
 v_1=v_2 &(j,x_{v_3})&N-v_3=2v_2+v_4\\
 v_2=v_3 &(j,x_{v_1})&N-v_1=2v_2+v_4\\
 v_3=v_4 &(j,x_{v_1})&N-v_1=v_2+2v_4
\end{array}
\]
To recover the tuple in any row, write the residual sum as
\(s=pv_2+qv_4\), and put \(D=2^m\).
Since \(v_2<D^2/4\) and \(D^2/2\le v_4<D^2\), we have
\(s\in[D^2/2,2D^2)\) if \(q=1\) and \(s\in[D^2,4D^2)\)
if \(q=2\). Consecutive scales give disjoint intervals in either
case, so \(s\) determines \(m\). If \(j=0\), \(v_2=0\).
Otherwise \(e=2^{m-j}\) gives
\(es\equiv p(e-1)x_{v_2}\pmod{D+1}\).
The integer \(p\) is \(1\) or \(2\), hence invertible modulo \(D+1\),
and \(0\le(e-1)x_{v_2}<D\). The residue determines \(x_{v_2}\),
then the residual sum gives \(v_4\).

Each row therefore has at most \(MK\) tuples, because \(0\le j<M\)
and the recorded coefficient is less than \(K\). Every other
nondecreasing quadruple gives 24 distinct positive ordered quadruples.
Every nondecreasing quadruple gives at most 24 ordered ones. It follows
that
\[
 R_+\le R_0\le24U_0\le R_++96MK .
\]
Together with~\eqref{eq:positive} this gives the two error bounds in
Theorem~\ref{thm:main}. At \(N=0\) the retained set and line sum are
empty, so the bounds hold there as well.

\section{Uniform growth of the remaining counts}\label{sec:growth}

We first give a linear upper bound. For a retained nondecreasing tuple
as above, record
\((x_{v_3},\,2^j+x_{v_1})\). The leading bit of the second coordinate
recovers \(j\), hence \(v_1\) and \(v_3\) are known. The residual
\(N-v_1-v_3=v_2+v_4\) recovers the others by the same argument.
For \(L_0=\lfloor\sqrt{N/2}\rfloor\), \(v_4\ge2(2^j)^2\) implies
\(2^j\le L_0\). If \(L_0=0\) there is no such tuple.
Otherwise the second coordinate is less than \(2L_0\), and
\(2L_0(x_{v_3}+1)\le N\). For \(x_{v_3}<L_0\) the last inequality
uses \(2L_0^2\le N\). For \(x_{v_3}\ge L_0\) it follows from
\(x_{v_3}(x_{v_3}+1)\le v_3\) and \(2v_3\le N\).
The rectangle contains at most \(2L_0\lfloor N/(2L_0)\rfloor\)
pairs. Thus \(U_0(N)\le N\) and \(R_0(N)\le24N\).

For the lower bound we construct many tuples of four distinct
positive binary squares. Assume \(N\ge2^{36}\). Set \(Q=16\).
Choose a power of two \(D\),
\(p\in\{2,8\}\), and \(h\in\{1,2\}\), with \(t=N/D^2\) satisfying
\begin{equation}\label{eq:cover}
 h/2+6/256+s_p\le t\le h-6/256+s_p,
 \qquad s_p=3/(4p^2).
\end{equation}
In units of \(1/256\) the four intervals are
\([137,253]\), \([182,298]\), \([265,509]\), and \([310,554]\).
Successive intervals overlap, and \(4\cdot137\le554\) joins successive
dyadic scales. Thus a choice exists. Since \(t<3\), we
must have \(D\ge2^{18}\). Put \(V=D/p\), \(B=V/Q\) and \(r=3-h\).
These are integral scales \(D>V>B\) with \(B\ge2048\).
We will use \(h\) summands at \(D\), one at \(V\), and \(r\) at \(B\).

Take real aggregate coefficients \(y=3V/4\), \(z=3rB/4\), and
solve \((D+1)x+(V+1)y+(B+1)z=N\) for \(x\).
Using \(y+z<D\) and \(0<t-s_p<3\) gives
\[
 0<t-s_p-x/D
 =\frac{3r/(4p^2Q^2)+(y+z)/D^2+(t-s_p)/D}{1+1/D}
 \le 3/2048+4/D<1/512.
\]
By~\eqref{eq:cover}, \(x\) lies at least \(11D/512\) from both
ends of \([hD/2,hD)\).

Choose an integer \(T\equiv N\pmod B\) nearest to \(x+y+z\), and put
\(\Delta=T-(x+y+z)\), \(W=(N-T)/B\).
The equations
\[
 x'+y'+z'=T,\qquad pQx'+Qy'+z'=W
\]
imply the required original sum. First solve over the reals with
\(z'=z\). Since \(W-(pQx+Qy+z)=-\Delta/B\), the change in \(x\)
is \(-(Q+1/B)\Delta/((p-1)Q)\). Its magnitude is at most \(17B/32\),
and the change in \(y\) is at most \(3B/2\), using \(|\Delta|\le B/2\).

Eliminating \(z'\) gives integer coefficients \(pQ-1,Q-1\) of
greatest common divisor \(\gcd(p-1,15)=1\). Hence there is an
integer solution, and all integer solutions are spaced along the
real line by the primitive step \((Q-1,1-pQ,(p-1)Q)\). Taking any
integer solution as origin, round the parameter of the adjusted real
solution to the nearest integer. This reaches an integer point
within \(pQ/2\) in each coordinate. From this point take all steps
with indices of magnitude at most \(B/(32pQ)\). Every kept point
differs in each coordinate from the adjusted real solution by at
most \(pQ/2+B/32\le B/16\).

Since \(B\le D/32\) and \(V=16B\), the resulting \(x',y',z'\) have
margins in \([hD/2,hD)\), \([V/2,V)\), \([rB/2,rB)\) of at least
\[
 11D/512-19B/32\ge3D/1024,\qquad
 V/4-25B/16>V/8,\qquad rB/4-B/16,
\]
respectively. There are at least \(B/(32pQ)\ge D/2^{19}\) such
integer triples, since \(2\lfloor u\rfloor+1\ge u\) for \(u\ge0\).

Exactly one scale \(H\) occurs twice. Its aggregate coefficient \(c\)
is at least \(3D/1024\) from both ends of \([H,2H)\). This was proved
for \(H=D\). For \(H=B\) the margin is \(7B/16\ge7D/2048\).
There are \(\min(c-H+1,2H-c-1)\ge3D/1024-1\) ordered ways to split
\(c\) into two coefficients in \([H/2,H)\). Remove at most one
equal pair and divide by two. This leaves at least \(D/1024\)
unordered splittings because \(D\ge2^{18}\).
All four squares are now positive and distinct. Summing their
coefficients by width recovers the aggregate triple, so different
triples or unordered splittings give different nondecreasing quadruples.
The greatest width occurs at most twice. This yields at least
\(D^2/2^{29}\ge N/2^{31}\)
such quadruples for every \(N\ge2^{36}\).

Consequently \(R_0\) and \(U_0\) are of order \(N\) uniformly for
large \(N\), and \(R,U\) are bounded below by the same linear bound.
Since \(K\le\sqrt{2N}\) and \(M=O(\log N)\), dividing the error
bounds by any of the corresponding counts proves the four ratios
asserted in Theorem~\ref{thm:main}, with relative error
\(O((\log N)/\sqrt N)\).

The full counts can be much larger. Let \(D\) tend to infinity
through powers of two and take \(N=3D(D+1)\). The number of ordered
choices of four coefficients at scale \(D\) is
\[
 [X^D]\frac{(1-X^{D/2})^4}{(1-X)^4}
 =\binom{D+3}{3}-4\binom{D/2+3}{3}+6
 =D^3/12+O(D^2).
\]
Repeated coefficients account for \(O(D^2)\) of these, by fixing
an equal pair of positions and choosing its common coefficient and
one other. Thus both full counts
are of order \(N^{3/2}\) along these targets. For example, at \(D=1024\)
the target \(N=3{,}148{,}800\) has \(90{,}286{,}915\) ordered
representations, of which \(89{,}476{,}611\) are exceptional.
The general upper bound
of order \(N^{3/2}\) follows also from~\eqref{eq:exceptions}, since
the all-equal-width case costs \(O(D^3)\) and the shorter terms cost
\(O(D^2\log D)\). Both counts take values of order \(N\) infinitely
often. There are \(O(\sqrt X)\) binary squares at most \(X\), since
each positive square with coefficient \(x\) exceeds \(x^2\). Hence
\(\sum_{N\le X} R(N)=O(X^2)\), which gives some \(N\in[X/2,X]\)
with \(R(N)=O(X)\) for arbitrarily large \(X\).

\section{Evaluation in polynomial bit time}\label{sec:evaluation}

Section~\ref{sec:exceptions} gives \(E_R,E_U\) using
\(O(\log(N+2))\) short coefficient evaluations. To compute \(F\),
first fix a width pattern. Its interval \(\mathcal I(w,t)\) has
a bounded number of affine lower and upper bounds in \(w,t\).
For an eliminated coordinate constant in \(u\), impose its
half-open test directly on \(w,t\). Otherwise one lower and one
upper endpoint describe that coordinate's constraint. Together
with \([I/2,I)\) this gives at most three of each kind. The length
is the positive part of the least upper endpoint minus the greatest
lower endpoint. Partition by which pair gives these endpoints,
using a fixed tie order, and retain positive lengths. This gives
at most nine regions specified by rational affine inequalities,
each with an affine weight.

The congruence \(g\mid f\) is
\[
 (J+1)t+(B+1)w\equiv N\pmod g.
\]
Put \(d=\gcd(J+1,g)\) and \(e=\gcd(B+1,d)\).
First solve \((B+1)w\equiv N\pmod d\). There are no solutions if
\(e\nmid N\). Otherwise write \(w=w_0+(d/e)r\) for its single
progression. Substitute into the original congruence, divide by
\(d\) and invert \((J+1)/d\) modulo \(g/d\). This gives
\(t=t_0+t_1 r+(g/d)s\) with \(r,s\in\Z\).
For modulus one use residue zero. These equations parametrise
the permitted integer pairs uniquely.

Clear denominators in the region inequalities. Strict bounds
on integer affine expressions become weak bounds shifted by one.
The feasible coordinates are bounded by the original box for
\(w,t\). Apply constraints on \(r\) alone first. For each row \(r\),
select the greatest lower bound and least upper bound on \(s\).
Splitting the range of \(r\) at their affine crossings gives
a bounded number of intervals on which the
real endpoints are two fixed affine functions \(L(r),U(r)\).
Impose \(L(r)\le U(r)\), with each endpoint row assigned once.
The integer limits are \(\lceil L(r)\rceil,\lfloor U(r)\rfloor\).
If a real fibre contains no integer, the upper integer limit equals
the lower limit minus one. The usual formulas for summing an
affine function over \(s\) give zero in that case as well.
These formulas are differences of two affine sums with the upper
endpoint and the lower endpoint minus one, so no product of
distinct floors occurs. After shifting the row range to start at
zero and negating floors for ceilings, the nonpolynomial sums
needed are the three moments
\[
 \sum_{r=0}^{n-1} P(r),\qquad
 \sum_{r=0}^{n-1} rP(r),\qquad
 \sum_{r=0}^{n-1} P(r)^2,\qquad
 P(r)=\left\lfloor\frac{\alpha r+\beta}{c}\right\rfloor,\quad c>0.
\]

The worked example in~\cite{floor} treats positive inputs and
sums from \(0\) through \(n\) inclusive. Here \(\alpha,\beta\)
may be signed. Divide them by \(c\) with remainders in \([0,c)\)
and expand after removing the affine quotient. The residual problem
has \(0\le\alpha,\beta<c\).
If \(n=0\) or \(\alpha=0\), its moments vanish. Otherwise put
\(h=P(n-1)\) and \(k_v=\lceil(cv-\beta)/\alpha\rceil\)
for \(1\le v\le h\). The indices with \(P(r)\ge v\) run from
\(k_v\) to \(n-1\). Thus the three moments are the sums over \(v\)
of \(n-k_v\), \(\binom n2-\binom{k_v}2\), and
\((2v-1)(n-k_v)\), respectively. Writing \(v=j+1\) gives
\[
 k_{j+1}=\left\lfloor\frac{cj+c-\beta+\alpha-1}{\alpha}\right\rfloor,
 \qquad 0\le j<h.
\]
One recursive call therefore supplies all three moments. The
successive moduli follow the Euclidean algorithm.

The arithmetic uses \(O(\log(N+2))\) operations per pattern,
including the congruences and the floor recursions. The number of
patterns is \(O(\log^3(N+2))\) because at most two greatest widths
occur. Initial integers have \(O(\log(N+2))\) bits by the fixed-size
affine calculations. Each recursive call has \(h<n\), a smaller
modulus, slope numerator \(c\) and intercept between \(0\) and \(2c\).
Hence all arguments have \(O(\log(N+2))\) bits. So do the moments,
which are sums of polynomially many terms of polynomial magnitude
in \(N+2\). The denominators of the affine weights within each
pattern have \(O(\log(N+2))\) bits, and a product of denominators
across all patterns still has polynomial bit length. Hence the
total is \(O(\log^4(N+2))\) arithmetic operations on integers of
polynomial bit length.

The exact counts \(R,U\) can also be computed in polynomial bit time.
For each of at most \((M+1)^4\) width assignments, use four coefficient
variables, setting the coefficient of a zero-width term to zero.
Decrease each strict integral upper bound by one to obtain a closed
box. The box and sum equation define a rational polytope in \(\mathbb R^4\).
For \(U\), take only nondecreasing widths and impose weak order at ties.
Dyer's four-dimensional counting theorem~\cite{dyer} applies directly.

\section*{Formal verification}

The standalone Lean file \texttt{Fast.lean} defines both counts from
binary words and computes the two rational estimates. In the namespace
\texttt{BinarySquares.Line}, theorems \texttt{fastCorrection\_eq} and
\texttt{fastEstimate\_eq} identify the executable corrections and estimates
with their formulas. Theorems \texttt{fast\_error} and \texttt{fast\_limit}
prove the error bounds and convergence for the full counts \(R,U\).
In \texttt{BinarySquares}, \texttt{mixed\_bounds} and \texttt{mixed\_limit}
give the growth bounds and convergence for the retained counts.

The bit-time analysis and the two growth regimes for the full counts
are written proofs in Sections~\ref{sec:evaluation} and~\ref{sec:growth},
respectively.
The original v1.2.0 release was checked with Lean~4.33.1 and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/tree/0df444a360eaa60ab8c11dca51a86af692955474}
{\texttt{0df444a}}. The audited proofs
use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The \href{https://github.com/barislabs/math-research/tree/v1.2.0}
{versioned repository} provides the proof sources and reproduction
instructions.

Palomar verified \texttt{BinarySquares.Line.fast\_error} and
\texttt{BinarySquares.Line.fast\_limit} in Lean~4.36.0. The registry
compared the Solution with the Challenge statements for the finite error
bounds and the convergence of each estimate divided by its corresponding
count to one. It checked the exported proof with Lean, con-ron and nanoda.
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000159&version=1}
{Palomar entry PALOMAR-2026-12-22-000159, version~1}.
Lean Doctor was used locally to inspect a saved build log.

\section*{Contributions and AI disclosure}

Baris Ari set the research goals, directed the agent work and decided
to release the results through BarisLabs, his personal research and
open-source project. At BarisLabs he studies how to guide and check
AI agents in support of scientific research and open-source work.
OpenAI Codex agents searched the literature, developed the mathematical
arguments, implemented the calculators and verification code,
formalised the results in Lean, and drafted and revised this paper.
Separate Codex agents reviewed the mathematics, checked that the
formal statements match the counting problem, and reviewed the Lean
proofs. Independent human mathematical review and priority remain
unconfirmed. Reuse terms and further acknowledgements are in the
\href{https://github.com/barislabs/math-research/blob/v1.2.0/CREDITS.md}
{repository credits}.

\section*{Source and licence}

This preprint adapts the paper by Baris Ari \(\cdot\) BarisLabs from
\href{https://github.com/barislabs/math-research/tree/v1.2.0/four-squares}
{BarisLabs Math Research v1.2.0}. It updates the presentation and adds the
verification record. The original text and this adaptation are available
under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
where BarisLabs controls the rights.


\begingroup
\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\raggedright

\bibitem{mfcs}
P.~Madhusudan, D.~Nowotka, A.~Rajasekaran and J.~Shallit.
\newblock Lagrange's theorem for binary squares.
\newblock In \emph{43rd International Symposium on Mathematical
Foundations of Computer Science (MFCS 2018)}, LIPIcs~117,
pp.~18:1--18:14, 2018.
\newblock \href{https://doi.org/10.4230/LIPIcs.MFCS.2018.18}
{doi:10.4230/LIPIcs.MFCS.2018.18}.

\bibitem{ordered}
J.~Shallit, The On-Line Encyclopedia of Integer Sequences.
\newblock \href{https://oeis.org/A290335}{A290335},
ordered representations as a sum of four binary squares.

\bibitem{unordered}
J.~Shallit, The On-Line Encyclopedia of Integer Sequences.
\newblock \href{https://oeis.org/A298731}{A298731},
unordered representations as a sum of four binary squares.

\bibitem{dlmf}
NIST Digital Library of Mathematical Functions.
\newblock \href{https://dlmf.nist.gov/26.9}{\S26.9,
Integer partitions: restricted number and part size},
identities~26.9.4 and~26.9.6.

\bibitem{floor}
OI Wiki contributors.
\newblock \href{https://oi-wiki.org/math/number-theory/euclidean/}
{Euclidean-like algorithm} (in Chinese), worked example on three floor sums.

\bibitem{dyer}
M.~Dyer.
\newblock On counting lattice points in polyhedra.
\newblock \emph{SIAM Journal on Computing}, 20 (1991), 695--707.
\newblock \href{https://doi.org/10.1137/0220044}{doi:10.1137/0220044}.

\end{thebibliography}
\endgroup
\end{document}